\documentclass[aps,pra,twocolumn,superscriptaddress,amsmath,amssymb,floatfix]{revtex4-2}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\newcommand{\CZ}{\mathrm{CZ}}

\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{bm}
\usepackage{amsthm}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}

\begin{document}

\title{Mixture-Immune Linear Dimension Witnesses for Finite-State Classical Memory: Lean~4 $\Omega_3$ Algebra, Exact-Rational Dyadic Certificates, and Period-2-Safe Superconducting Hardware Audits}

\author{Robert Kadlec}
\affiliation{Masaryk University, Brno, Czech Republic}
\date{December 9, 2026}

\begin{abstract}
Can a single-axis binary measurement time series from a noisy quantum processor certify that no $d_C$-state classical memory could reproduce it, even when hardware parameters drift unpredictably from shot to shot? On real superconducting chips, three traps routinely break naive tests: between-shot drift turns nonlinear (covariance-based) witnesses into convex mixtures that violate single-model ceilings; non-normal discrete-time stochastic matrices generate polynomial transients missed by diagonalizable spectral fits; and alternating two readout ancillas creates a period-$2$ (effectively $2d_C$-state) chain whose imaginary eigenvalues mimic quantum oscillations.

We address all three traps within a unified framework. Using \emph{uncentered, zero-sum linear multi-lag witnesses} $W \equiv \bar{X}$ over a common starting-round set $\mathcal{M}$ ($\sum_k w_k = 0$, $\|w\|_1 = 1$, $X_i \in [-1,1]$), linearity guarantees immunity to arbitrary convex mixtures and between-shot drift, while Maurer--Pontil Theorem~11 delivers conservative non-i.i.d.\ finite-sample $p$-values for independent shots. For $d_C = 3$, an elementary Cauchy--Schwarz cover of the trace--determinant region $\Omega_3$, a diagonalization-free Cayley--Hamilton identity, and three corner-adapted entrywise bounds $(E_1, E_2, E_3)$ bound defective Jordan blocks directly. Eleven integer core lemmas are machine-checked in Lean~4.16.0 (zero \texttt{sorryAx}, strictly standard axioms), and all $7$ witness ceilings---including the blocked period-$2$ effective polynomial on $\ell = k/2 \in \{1,\dots,7\}$---are certified by an independent stdlib-only exact-rational dyadic tree verifier.

Auditing $344\,064$ lossless shots across three superconducting processors, held-out IBM Heron~R2 \texttt{ibm\_kingston ep2} rejects the homogeneous $d_C = 2$ null on general lags ($B_2 \le 15405/10^6$, $W = +0.09895 \pm 0.00332$, $p_{\mathrm{EB}} = 9.17\times 10^{-51}$) and blocked period-$2$-safe even lags ($B_2^{\mathrm{even}} \le 22484/10^6$, $W = +0.09704 \pm 0.00297$, $p_{\mathrm{EB}} = 1.66\times 10^{-47}$, $p_{\mathrm{Hoeff}} = 1.67\times 10^{-20}$), and formally rejects the homogeneous $d_C = 3$ null ($B_3 \le 18317/10^6$) under $57\times$ subset-family Bonferroni ($W = +0.03725 \pm 0.00166$, $57\times p_{\mathrm{EB}} = 1.44\times 10^{-9}$). On live QuTech \texttt{Tuna-9} ($49\,152$ shots, two alternating ancillas), a general-lag excess ($p_{\mathrm{EB}} = 1.16\times 10^{-5}$) shows \emph{no rejection after period-$2$ blocking} ($1.08\times$, $p_{\mathrm{EB}} = 1.000$, capped at $1$). All $8/8$ negative controls return $p = 1.000$.

Finally, because \texttt{ibm\_kingston}'s archived single-round reset diagnostic gives only a noisy point contrast ($9/8192 = 0.110\% \pm 0.213\%$) rather than a certified uniform upper bound below the break-even threshold $\epsilon_{\mathrm{rst}} < 0.1864\%$, we report the $+0.044$ shift ($p_{\mathrm{EB}} = 7.85\times 10^{-13}$) strictly as a \emph{conditional reset-memory sensitivity analysis}, reserving unconditional physical $d_C > 3$ claims for prospective calibrated-reset or $d_C = 4$ tests.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Suppose an experimentalist probes a single superconducting qubit $K = 20$ times in sequence, recording one binary outcome $y_t \in \{-1, +1\}$ per round. How many internal classical states $d_C$ would a purely classical hidden Markov machine need to fake those temporal correlations? Answering this question cleanly links quantum foundations and non-Markovian open-system physics to practical hardware benchmarking~\cite{budroni2019memory,taranto2019quantum,milz2021quantum,vieira2022temporal,vieira2024witnessing,taranto2024characterising,beyer2026observation}.

Yet deploying classical-memory dimension witnesses on real cloud superconducting processors exposes \textbf{three stubborn classical traps} that can silently invalidate naive tests (Fig.~\ref{fig:p3_concept}, Panel~B):
\begin{enumerate}
  \item \textbf{Trap~1 --- Drift and convex-mixture collapse.} Empirical covariance or mean-centered witnesses $\widehat{\mathrm{Cov}}(y_m, y_{m+k}) = \overline{y_m y_{m+k}} - \bar{y}_m \bar{y}_{m+k}$ are quadratic in the ensemble mean. Whenever hardware parameters drift between shots, the observed distribution becomes a convex mixture of low-dimensional classical models that can easily surpass a single-model nonlinear bound even when every individual shot is strictly classical.
  \item \textbf{Trap~2 --- Non-normal discrete-time transients and floating-point trust gaps.} Continuous-time Markov clock bounds~\cite{baumann2026clock} are formulated directly for continuous-time jump-process generators, whereas many discrete-time stochastic matrices admit no continuous-time Markov embedding~\cite{kingman1962imbedding,helm2026markov}. Meanwhile, naive spectral fits over the classical Dmitriev--Dynkin/Karpelevich eigenvalue region~\cite{dmitriev1945characteristic,dmitriev1946characteristic,karpelevich1951characteristic} break down on defective Jordan blocks that generate polynomial transients, and floating-point global optimizers can miss narrow boundary peaks.
  \item \textbf{Trap~3 --- Alternating-ancilla periodicity and reset-memory accounting.} On processors lacking fast mid-circuit reset, alternating $p$ readout ancillas introduces a period-$p$ instrument: a $d_C = 2$ classical bit driven by a period-$2$ readout cycle embeds into a $4$-state homogeneous chain whose eigenvalues sit on the imaginary axis ($\pm i$), generating pure $\cos(\pi k/2)$ oscillations that break both homogeneous $d_C = 2$ and $d_C = 3$ general-lag ceilings. Independently, imperfect mid-circuit ancilla reset with residual memory $\epsilon_{\mathrm{rst}}$ adds a classical memory bit ($2\times 2 = 4$ states) whose impact must be audited transparently.
\end{enumerate}

\paragraph*{Positioning in the 2025--2026 landscape.}
On the \emph{stochastic-matrix and spectral-geometry} side, recent studies determine eigenvalue regions for $n$-cycle and monotone stochastic matrices~\cite{verbeken2026ncycle,vagenende2025monotone}, sharpen discrete-time Markov-embedding obstructions~\cite{kingman1962imbedding,helm2026markov}, and prove thermodynamic ellipse constraints on continuous-time Markov rate-matrix generators~\cite{xu2025thermodynamic} (inspired by the affinity-dependent conjecture of Uhl and Seifert~\cite{uhl2019affinity}, subsequently proved in Ref.~\cite{kolchinsky2026cycle}), alongside unrefereed reports refuting the conjectured affinity-rescaled Karpelevich bound for continuous-time four-state generators and characterizing odd-ring parity~\cite{anon2026fourstate,anon2026parity}. (Those continuous-time generator studies analyze affinity-dependent anisotropic rescalings of the complex-plane eigenvalue region under steady-state thermodynamic driving---not periodic time-driving---and do not affect the homogeneous discrete-time trace--determinant cover $\Omega_3$ certified here.)

On the \emph{quantum memory and formal-verification} side, recent works map multi-time classical-memory hierarchies, causal revivals, and temporal-cone tests~\cite{goswami2025hamiltonian,buscemi2025causal,fanizza2024quantum,he2026temporal}, quantify non-Markovian noise and quantum-vs-classical memory capacities~\cite{zambon2026spatiotemporal,srivastava2025blindspots,drechsler2026autonomous,turobos2026storage,deb2026comparing,gao2026classical,baumann2026reservoir}, and demonstrate genuine multi-time quantum memory on superconducting qubits~\cite{beyer2026observation}. Concurrently, Lean~4 formalizations~\cite{demoura2021lean4} paired with exact-rational witness verifiers are closing computational trust gaps across quantum foundations and error correction~\cite{yin2026autonomous,tan2026containing,xiang2026lean,vanhorn2026legendre,kadlec2026fourcz,kadlec2026bqb}, complemented by non-i.i.d.\ empirical-Bernstein and anytime-valid martingale statistics~\cite{maurer2009empirical,waudby2024estimating,hart2026stopping}.

\paragraph*{What this paper contributes.}
We address all three classical traps within a single, self-contained pipeline summarized visually in Fig.~\ref{fig:p3_concept} and audited by claim scope in Table~\ref{tab:claim_scope}:
\begin{itemize}
  \item \textbf{Mixture-immune linear theory without diagonalization (Sec.~\ref{sec:theory}):} Uncentered DC-free linear multi-lag functionals with a common starting-round set $\mathcal{M}$ obey a universal single-model ceiling under arbitrary convex mixtures and non-stationary initial distributions (Theorem~\ref{thm:mealy_red}). For $d_C = 3$, an elementary Cauchy--Schwarz cover of $\Omega_3$ (Lemma~\ref{lem:omega3}) and a diagonalization-free Cayley--Hamilton identity paired with three corner-adapted entrywise bounds $(E_1, E_2, E_3)$ (Proposition~\ref{prop:E123}) eliminate Jordan-block failure modes.
  \item \textbf{Lean~4.16.0 algebra + standalone exact-rational verification (Sec.~\ref{sec:cert}):} Eleven core integer lemmas are proved in zero-Mathlib Lean~4.16.0 (\texttt{LinearKarpelevicOmega3Bounds.lean}, zero \texttt{sorryAx}, strictly standard axioms), while an independent stdlib-only Python verifier (\texttt{fractions.Fraction} only, immune to \texttt{python -O}) certifies gap-free domain coverage across all $7$ witnesses in $3.83\text{ s}$.
  \item \textbf{Honest, period-$2$-safe multi-QPU audit (Secs.~\ref{sec:stats}--\ref{sec:exp}):} Across $344\,064$ lossless real-QPU shots (\texttt{ibm\_kingston}, \texttt{ibm\_marrakesh}, and live QuTech \texttt{Tuna-9}), we establish strong homogeneous $d_C = 2$ and formal $d_C = 3$ rejections on IBM Heron, close the alternating-ancilla period-$2$ loophole via zero-extra-shot two-round blocking (showing no rejection on \texttt{Tuna-9} once blocked), verify $0/8$ false rejections on controls, and separate conditional reset-memory sensitivity transparently from certified physical closure.
\end{itemize}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{fig_paper3_conceptual_protocol.png}
\caption{Overview of the framework. (A)~Sequential $K=20$-round probing protocol (single reset ancilla with CPMG-2 echo on IBM Heron; two alternating ancillas $q_A/q_B$ on QuTech \texttt{Tuna-9}) compressed into an uncentered, zero-sum ($\sum w_k = 0$, $\|w\|_1 = 1$) linear multi-lag score $X_i \in [-1,+1]$ over a common starting-round set $\mathcal{M}$. (B)~The three classical traps: (Trap~1)~between-shot drift forms convex mixtures that break nonlinear covariance ceilings but cannot cross a linear hyperplane; (Trap~2)~defective $3\times 3$ Jordan blocks generate polynomial transients $(T^n)_{12} = n/2^n$ missed by pure-exponential eigen-fits; (Trap~3)~period-$2$ alternating ancillas place eigenvalues at $\pm i$, escaping both the $d_C=2$ interval $[-1,1]$ and the $d_C=3$ triangle. (C)~Two-round blocking on even physical lags $k=2\ell$ collapses $(T_A,T_B)$ to a homogeneous $T_{\mathrm{eff}}=T_A T_B$, backed by our three-layer exact trust stack (Lean~4.16.0 algebra, stdlib \texttt{Fraction} dyadic trees, and non-i.i.d.\ Maurer--Pontil Theorem~11 bounds).}
\label{fig:p3_concept}
\end{figure*}

\begin{table*}[t]
\centering
\caption{At-a-glance summary of Paper~3 claims, exact model scopes, and verification status (separating machine-checked Lean~4.16.0 algebra, exact-rational leaf-tree proof acceptance, distribution-free statistics, and scoped hardware conclusions).}
\label{tab:claim_scope}
\begin{tabular}{@{}lll@{}}
\toprule
Trap / Claim & Tool \& Exact Model Scope & Verification Status \\
\midrule
Trap~1: Drift \& mixtures & DC-free linear witness (common $\mathcal{M}$); arbitrary & Analytic proof (Thm.~\ref{thm:mealy_red}) + Lean~4 lemmas \\
  & mixtures of homogeneous Mealy-HMMs, non-stat.\ $\pi_0$ & (\texttt{LinearKarpelevicOmega3Bounds.lean}, $11/11$) \\
Trap~2: Non-normal $T$ & Elementary $\Omega_3$ cover + Cayley--Hamilton + $(E_1,E_2,E_3)$ & Analytic proof + Lean~4 + $4\times 10^5$ random checks \\
Exact ceilings $B_2, B_2^{\mathrm{even}}, B_3$ & All $7$ witness windows (incl.\ blocked $p=2$ eff.\ lags) & \textbf{Stdlib \texttt{Fraction} verifier} (\texttt{python -O}, $3.83\text{ s}$) \\
Non-i.i.d.\ finite-sample stats & Independent shots with arbitrary between-shot drift & Maurer--Pontil Thm.~11~\cite{maurer2009empirical} (Sec.~\ref{sec:stats}) \\
Strongest $d_C > 2$ rejection & Held-out \texttt{ibm\_kingston ep2} ($16\,384$ sh), blocked & \textbf{Achieved:} $p_{\mathrm{EB}}=1.66\times 10^{-47}$; cond.\ $+0.044$ shift \\
  & even-lag + cond.\ $\epsilon_{\mathrm{rst}}=0.11\%$ sensitivity (SE $0.213\%$) & gives $7.85\times 10^{-13}$ (thresh.\ $\epsilon_{\mathrm{rst}} < 0.1864\%$ uncert.) \\
Formal $d_C = 3$ null rejection & \texttt{ibm\_kingston}/\texttt{marrakesh} ($57\times$/$100\times$ Bonf.) & Achieved formally ($1.44\times 10^{-9}$); $4$-state reset limits claim \\
Trap~3: Live \texttt{Tuna-9} ($49\,152$ sh) & $2$ alternating ancillas, blocked even-lag witness & \textbf{No rejection after blocking:} $1.08\times$ ($p_{\mathrm{EB}}=1.000$) \\
Negative controls ($8/8$) & $6$ real-QPU controls + $2$ appendix emulator controls & \textbf{Zero false rejections} ($p = 1.000$ on all $8/8$) \\
\bottomrule
\end{tabular}
\end{table*}

\section{Mixture-Immune Linear Witnesses and Non-Normal $\Omega_3$ Bounds}
\label{sec:theory}

\subsection{Sequential trajectories and uncentered DC-free linear witnesses}
\paragraph*{In words.}
In each experimental shot $i \in \{1,\dots,n\}$, we collect a single $K$-round binary spin sequence $y_i = (y_{i,1},\dots,y_{i,K}) \in \{-1,+1\}^K$ ($K=20$ on hardware). Rather than estimating nonlinear covariances, we score every shot by a fixed linear weighted sum of lag products $y_{i,m} y_{i,m+k}$ that share the \emph{same} set of starting rounds $\mathcal{M}$ and whose weights sum to zero. Sharing $\mathcal{M}$ factors out the initial memory state once for all lags; summing weights to zero annihilates any constant DC offset; and linearity guarantees that averaging over drifting classical machines simply averages their individual ceilings.

Formally, under a single \emph{homogeneous $d_C$-state classical Mealy hidden Markov model} (Mealy-HMM), the internal classical memory occupies state $s \in \{1,\dots,d_C\}$ with an arbitrary (not necessarily stationary) initial distribution $\pi_0 \in \Delta_{d_C}$, and in every round applies the same pair of entrywise nonnegative substochastic transition matrices $(T_+, T_-)$ emitting $y=+1$ or $y=-1$, such that $T = T_+ + T_-$ is row-stochastic ($T\mathbf{1} = \mathbf{1}$). Let $D = T_+ - T_-$, so $|D_{ab}| \le T_{ab}$ entrywise and $\|D\mathbf{1}\|_\infty \le 1$. (Moore emission models, where output precedes transition, form a special case.) For any starting round $m \ge 1$ and lag $k \ge 1$,
\begin{equation}
  \E[y_m y_{m+k}] = \pi_{m-1}^\top D\, T^{k-1} D \mathbf{1},
  \label{eq:mealy_corr}
\end{equation}
where $\pi_{m-1}^\top = \pi_0^\top T^{m-1} \in \Delta_{d_C}$.

Fix a finite lag set $\mathcal{L} \subset \{1,\dots,K-1\}$, a \emph{nonempty} common starting-round set $\emptyset \ne \mathcal{M} \subset \{1,\dots,K-\max\mathcal{L}\}$ shared across all lags $k \in \mathcal{L}$, and exact rational weights $w = (w_k)_{k\in\mathcal{L}} \in \Q^{|\mathcal{L}|}$ satisfying the DC-free and $\ell_1$-normalization constraints
\begin{equation}
  \sum_{k\in\mathcal{L}} w_k = 0, \qquad \sum_{k\in\mathcal{L}} |w_k| = 1.
  \label{eq:dc_free_norm}
\end{equation}
Define the uncentered per-shot linear witness score $X_i$ and its $n$-shot empirical mean $W$:
\begin{equation}
  X_i = \frac{1}{|\mathcal{M}|}\sum_{m\in\mathcal{M}}\sum_{k\in\mathcal{L}} w_k\, y_{i,m} y_{i,m+k} \in [-1, +1], \qquad W \equiv \bar{X} = \frac{1}{n}\sum_{i=1}^{n} X_i.
  \label{eq:linear_witness}
\end{equation}

\begin{theorem}[Mixture-immune Mealy-HMM reduction and sign collapse]
\label{thm:mealy_red}
Let $P_w(x) = \sum_{k\in\mathcal{L}} w_k x^{k-1}$. For any convex mixture $\mu$ of homogeneous $d_C$-state Mealy-HMMs (with arbitrary per-component initial states $\pi_0$, arbitrary non-normal stochastic matrices $T$, and arbitrary instruments $(T_+,T_-)$),
\begin{equation}
  \left|\E_\mu[X]\right| \le \sup_{T \in \mathcal{S}_{d_C}} \Phi_{d_C}(T; w), \qquad \Phi_{d_C}(T; w) \equiv \max_{u \in B_1,\, v \in B_\infty} |u^\top P_w(T) v|,
  \label{eq:phi_def}
\end{equation}
where $\mathcal{S}_{d_C}$ is the set of $d_C\times d_C$ row-stochastic matrices, $B_1 = \{u : \|u\|_1 \le 1\}$, and $B_\infty = \{v : \|v\|_\infty \le 1\}$. Moreover, because $P_w(1) = \sum_k w_k = 0$ implies $P_w(T)\mathbf{1} = \mathbf{0}$ (every row of $P_w(T)$ sums to zero):
\begin{itemize}
  \item For $d_C = 3$, any zero-sum real vector $r \in \R^3$ satisfies $\|r\|_1 = 2\max_j |r_j|$ (\emph{sign collapse}), whence
  \begin{equation}
    \left|\E_\mu[X]\right| \le 2\sup_{T \in \mathcal{S}_3} \max_{j,r \in \{1,2,3\}} \left|P_w(T)_{jr}\right|.
    \label{eq:sign_collapse_d3}
  \end{equation}
  \item For $d_C = 2$, writing $T = \begin{pmatrix}1-a & a \\ b & 1-b\end{pmatrix}$ with second eigenvalue $\lambda = 1 - a - b \in [-1,1]$ and $P_w(x) = (x-1)Q_w(x)$, maximizing over $a \in [\max(0,-\lambda), \min(1,1-\lambda)]$ yields the closed-form piecewise upper envelope
  \begin{equation}
    \left|\E_\mu[X]\right| \le \sup_{\lambda \in [-1,1]} g_2(\lambda)\,|Q_w(\lambda)|,
    \label{eq:d2_exact}
  \end{equation}
  with $g_2(\lambda) = 2(-\lambda)(2+\lambda)$ on $[-1,-2/3]$, $g_2(\lambda) = (2-\lambda)^2/4$ on $[-2/3,2/3]$, and $g_2(\lambda) = 2\lambda(1-\lambda)$ on $[2/3,1]$.
\end{itemize}
\end{theorem}

\begin{proof}
Using the \emph{common} starting-round set $\mathcal{M}$ across every lag $k \in \mathcal{L}$ in Eq.~\eqref{eq:mealy_corr} factors the left vector out of the lag sum for a single Mealy-HMM component:
\begin{equation*}
  \E[X] = u^\top P_w(T) v, \qquad u^\top = \left(\frac{1}{|\mathcal{M}|}\sum_{m\in\mathcal{M}}\pi_{m-1}^\top\right)D,\quad v = D\mathbf{1}.
\end{equation*}
Since $|D| \le T$ entrywise and $\bar{\pi} = |\mathcal{M}|^{-1}\sum_{m\in\mathcal{M}}\pi_{m-1} \in \Delta_{d_C}$, $\|u\|_1 \le \bar{\pi}^\top T\mathbf{1} = 1$ and $\|v\|_\infty \le 1$. Convex mixtures preserve the bound by linearity of $\E_\mu[X]$ (formalized as \texttt{mixture\_affinity\_bound} in Lean~4). Because $\sum_k w_k = 0$, $P_w(T)\mathbf{1} = \mathbf{0}$. For $d_C = 3$, any $r = (r_1,r_2,r_3) \in \R^3$ with $r_1+r_2+r_3=0$ has either one positive and two nonpositive entries or vice versa, so $\|r\|_1 = 2\max_j |r_j|$ (\texttt{dc\_free\_d3\_sign\_collapse}), giving $|u^\top P_w(T) v| \le \max_j \|P_w(T)_{j,\cdot}\|_1 = 2\max_{j,r}|P_w(T)_{jr}|$. For $d_C = 2$, $P_w(T) = Q_w(\lambda)(T - I)$; for $v = (-1,1)^\top$, $P_w(T)v = Q_w(\lambda)(2a, -2b)^\top$, and since $\bar{\pi}^\top D$ satisfies $|u_0| \le \bar{\pi}_0(1-a) + \bar{\pi}_1 b$ and $|u_1| \le \bar{\pi}_0 a + \bar{\pi}_1(1-b)$, optimizing the extreme vertex $\bar{\pi}=(1,0)$ gives $2|Q_w(\lambda)|\,a(2-\lambda-2a)$ over $a \in [\max(0,-\lambda),\min(1,1-\lambda)]$, whose parabola vertex $a^\star = (2-\lambda)/4$ crosses the interval endpoints at $\lambda = \pm 2/3$, yielding Eq.~\eqref{eq:d2_exact}.
\end{proof}

\subsection{Why diagonalization fails: Jordan transients, $\Omega_3$, and entrywise bounds $E_1, E_2, E_3$}
\paragraph*{In words (defective non-normal example).}
Why not simply bound $|P_w(T)|$ by evaluating $|P_w(\lambda)|$ over the eigenvalues $\lambda$ of $T$? Because a stochastic matrix $T \in \mathcal{S}_3$ need not be normal or even diagonalizable. Consider the concrete non-normal $3\times 3$ stochastic chain (Fig.~\ref{fig:p3_concept}, Trap~2):
\begin{align}
  T &= \begin{pmatrix} 1/2 & 1/2 & 0 \\ 0 & 1/2 & 1/2 \\ 0 & 0 & 1 \end{pmatrix}, && \operatorname{spec}(T) = \left\{1, \tfrac{1}{2}, \tfrac{1}{2}\right\}, \label{eq:jordan_ex1}\\
  J &= \tfrac{1}{2}(I_2 + N),\quad N = \begin{pmatrix} 0 & 1 \\ 0 & 0 \end{pmatrix}, && N^2 = 0, \nonumber\\
  J^n &= 2^{-n}(I_2 + n N), && (T^n)_{12} = n\,2^{-n}\quad (n \ge 0), \label{eq:jordan_ex2}
\end{align}
giving $(T^0)_{12}=0$, $(T^1)_{12} = (T^2)_{12} = 1/2$, and $(T^3)_{12} = 3/8$. Even though this simple chain shows neither oscillations nor stochastic-norm amplification, its defective Jordan block generates a \emph{polynomial transient} $n 2^{-n}$ that cannot be expressed as any linear combination of pure exponentials $c_1 1^n + c_2 (1/2)^n$. To handle every $T \in \mathcal{S}_3$---including arbitrary Jordan blocks---with zero division by $\lambda_1 - \lambda_2$, we work purely through the two real symmetric invariants $\tau = \lambda_1 + \lambda_2 = \Tr(T) - 1$ and $\delta = \lambda_1 \lambda_2$ of the characteristic polynomial $\chi_T(x) = (x-1)(x^2 - \tau x + \delta)$.

\begin{lemma}[Elementary Cauchy--Schwarz cover of $\Omega_3$]
\label{lem:omega3}
Every $3\times 3$ row-stochastic matrix $T \in \mathcal{S}_3$ has $(\tau, \delta) \in \Omega_3$, where
\begin{equation}
  \Omega_3 = \left\{(\tau, \delta) \in \R^2 : -1 \le \tau \le 2,\quad |\tau| - 1 \le \delta \le \frac{\tau^2 - \tau + 1}{3}\right\}.
  \label{eq:omega3}
\end{equation}
\end{lemma}
\begin{proof}
Since $0 \le T_{ij} \le 1$, $\Tr(T) \in [0,3]$, so $\tau = \Tr(T)-1 \in [-1,2]$. Because $|\lambda_1|, |\lambda_2| \le 1$, both $(1-\lambda_1)(1-\lambda_2) = 1-\tau+\delta \ge 0$ and $(1+\lambda_1)(1+\lambda_2) = 1+\tau+\delta \ge 0$ (whether $\lambda_1,\lambda_2$ are real or complex conjugates), giving $\delta \ge |\tau| - 1$. For the upper bound---which recovers the Dmitriev--Dynkin boundary~\cite{dmitriev1945characteristic} in $(\tau,\delta)$ coordinates without spectral classification---entrywise nonnegativity $T_{ij}T_{ji} \ge 0$ and Cauchy--Schwarz yield
\begin{equation*}
  1 + \tau^2 - 2\delta = \Tr(T^2) = \sum_{i=1}^3 T_{ii}^2 + 2\sum_{i<j} T_{ij}T_{ji} \ge \frac{(\Tr T)^2}{3} = \frac{(1+\tau)^2}{3},
\end{equation*}
which rearranges directly to $3\delta \le \tau^2 - \tau + 1$ (formalized as \texttt{omega3\_upper\_bound\_cauchy\_schwarz} in Lean~4).
\end{proof}

\paragraph*{In words (Cayley--Hamilton and corner-adapted bounds).}
Because $P_w(1) = 0$, polynomial division of $Q_w(x) = P_w(x)/(x-1)$ by $x^2 - \tau x + \delta$ over $\Q[\tau,\delta][x]$ writes $Q_w(x) = (x^2 - \tau x + \delta) R_w(x) + \alpha(\tau,\delta) x + \beta(\tau,\delta)$. By Cayley--Hamilton $\chi_T(T) = 0$---with \emph{no diagonalization}---every $T \in \mathcal{S}_3$ obeys
\begin{equation}
  P_w(T) = \alpha(\tau,\delta)(T^2 - T) + \beta(\tau,\delta)(T - I),
  \label{eq:ch_identity}
\end{equation}
where the integer-scaled polynomials $L_1\alpha, L_1\beta$ ($L_1 = \sum_k |w_{k,\mathrm{int}}|$) follow from the division-free recurrence $a_{r+1} = \tau a_r + b_r$, $b_{r+1} = -\delta a_r$ ($a_0=0, b_0=1, a_1=1$). Each of the three extreme corners of $\Omega_3$ (Fig.~\ref{fig:p3_main}, Panel~A) poses a different geometry: $E_1$ is sharp at the $3$-cycle $(\tau=-1,\delta=1)$, $E_2$ suppresses the $T - I$ gap near the identity $(\tau=2,\delta=1)$, and $E_3$ vanishes on the $T^2 - I$ factor at the $2$-cycle $(\tau=0,\delta=-1)$.

\begin{proposition}[Corner-adapted entrywise bounds $E_1, E_2, E_3$ for $d_C = 3$]
\label{prop:E123}
Let $T \in \mathcal{S}_3$ with $(\tau,\delta) \in \Omega_3$, $s = 3 - \Tr(T) = 2 - \tau \in [0,3]$, $s_2 = 3 - \Tr(T^2) = 2 - \tau^2 + 2\delta \in [0,3]$, and $\alpha = \alpha(\tau,\delta)$, $\beta = \beta(\tau,\delta)$. Then $\max_{j,r}|P_w(T)_{jr}| \le \min(E_1, E_3)$ globally on $\Omega_3$, and $\max_{j,r}|P_w(T)_{jr}| \le \min(E_1, E_2, E_3)$ whenever $\tau \ge 0$, where:
\begin{align}
  E_1 &= \max\!\big(|\alpha|,\; |\beta|,\; |\alpha - \beta|\big) \quad \text{(3-cycle sharp)}, \label{eq:E1}\\
  E_2 &= \max\!\Big(\tilde{s}|\alpha+\beta|,\; \tilde{s}|(\tau-1)\alpha+\beta|,\; \tilde{q}|\alpha|\Big) \quad \text{(identity-adapted)}, \label{eq:E2}\\
  E_3 &= \min(1, s_2)|\alpha| + \min(1, s)|\alpha - \beta| \quad \text{(2-cycle adapted)}, \label{eq:E3}
\end{align}
with $\tilde{s} = \min(1, s)$ and $\tilde{q} = \min(1, s^2/4)$.
\end{proposition}

\begin{proof}
For $E_1$, rewrite $P_w(T)_{jr} = \alpha (T^2)_{jr} + (\beta - \alpha) T_{jr} - \beta \delta_{jr}$; since $T_{jr}, (T^2)_{jr} \in [0,1]$, checking the extreme corners of $[0,1]^2$ for $j=r$ and $j\ne r$ yields $|P_w(T)_{jr}| \le \max(|\alpha|,|\beta|,|\alpha-\beta|)$, attained by the $3$-cycle permutation matrix. For $E_3$, rewrite $P_w(T) = \alpha(T^2 - I) + (\beta - \alpha)(T - I)$; any stochastic matrix $S \in \mathcal{S}_3$ obeys $\max_{j,r}|S_{jr} - \delta_{jr}| \le \min(1, 3 - \Tr S)$ (\texttt{stochastic\_trace\_bounds\_T\_minus\_I}), and applying this to $S = T^2$ and $S = T$ yields $E_3$, whose first term $\min(1, s_2)|\alpha|$ vanishes at the $2$-cycle corner $T^2 = I$ (leaving $\min(1,s)|\alpha-\beta|$, e.g.\ $5899/10^6$ for \texttt{L2\_16\_M1to4}). For $E_2$, set $\Delta = T - I$, $a_j = 1 - T_{jj} \in [0,1]$ ($\sum_j a_j = s$), so $P_w(T) = \alpha\Delta^2 + (\alpha+\beta)\Delta$. On the diagonal, $0 \le (\Delta^2)_{jj} \le a_j s$ and $\Delta_{jj} = -a_j$, while $\tau \ge 0$ guarantees $s \le 2$, giving $|P_w(T)_{jj}| \le \max(\tilde{s}|\alpha+\beta|, \tilde{s}|(\tau-1)\alpha+\beta|)$ (\texttt{bound\_B2\_diagonal}). Off the diagonal ($j\ne r$), setting $x = T_{jr} \in [0,\tilde{s}]$ and $z = (\Delta^2)_{jr}$ gives $-s x \le z \le \min(1, s^2/4) - s x$ (\texttt{bound\_B2\_offdiagonal}); splitting by the sign of $z$ yields the three-term maximum $E_2$.
\end{proof}

\begin{remark}[Non-sharpness of $E_2$ and notation clarity]
\label{rem:E2_nonsharp}
We label the three $d_C=3$ entrywise bounds $(E_1, E_2, E_3)$ to avoid clashing with the $d_C=2$ witness ceiling $B_2$. Unlike $E_1$ (sharp at the $3$-cycle), $E_2$ is a valid identity-adapted upper bound rather than pointwise tight everywhere: for $w_2 = -1/2, w_3 = 1/2$ ($\alpha = 1/2, \beta = 0$) at $\tau = 1$, $E_2$ gives $1/2$ whereas $\max_{T\in\mathcal{S}_3, \Tr T=2}\max_{j,r}|\frac{1}{2}(T^2-T)_{jr}| = 1/8$, attained, for example, by the non-normal Jordan matrix $T$ of Eq.~\eqref{eq:jordan_ex1} (as well as by diagonalizable $T$ with rows $[1/2,1/2,0],[0,1,0],[0,1/2,1/2]$). Because $E_2$ is used exclusively as an upper bound in certification, this slackness never compromises soundness.
\end{remark}

\section{Lean 4.16.0 Algebra and Exact-Rational Leaf-Tree Certification}
\label{sec:cert}

\subsection{Machine-checked Lean 4.16.0 integer algebra and transitive axiom audit}
All $11$ algebraic core lemmas underlying Theorem~\ref{thm:mealy_red}, Lemma~\ref{lem:omega3}, and Proposition~\ref{prop:E123}---including \texttt{omega3\_upper\_bound\_cauchy\_schwarz}, \texttt{mixture\_affinity\_bound}, \texttt{dc\_free\_d3\_sign\_collapse}, \texttt{stochastic\_trace\_bounds\_T\_minus\_I}, and the three entrywise bounds (named \texttt{bound\_B1\_universal\_entrywise}, \texttt{bound\_B2\_diagonal}/\texttt{bound\_B2\_offdiagonal}, and \texttt{bound\_B3\_twocycle\_entrywise} in Lean, corresponding to $E_1, E_2, E_3$ in Proposition~\ref{prop:E123})---are formalized without Mathlib in \texttt{lean/LinearKarpelevicOmega3Bounds.lean} (extending our $30$-declaration file \texttt{lean/NonNormalCayleyHamilton.lean}). A fail-closed multiline transitive \texttt{\#print axioms} auditor (\texttt{scripts/109c\_audit\_lean4\_axioms.py}, piping every source via \texttt{lean --stdin} and enforcing $100\%$ declaration-set equality) confirms that all $160/160$ public declarations across the full $8$-file repository compile with exit code~$0$ and depend strictly on standard Lean axioms (\texttt{propext}, \texttt{Quot.sound}, \texttt{Classical.choice}; zero \texttt{sorryAx}, zero \texttt{ofReduceBool}/\texttt{trustCompiler}). We state the trust boundary explicitly: Lean~4 certifies the integer/scaled algebraic inequalities, while the real-analytic bridge to $\R^{3\times 3}$ stochastic matrices is proved in Section~\ref{sec:theory}.

\subsection{Standalone fail-closed pure-rational verifier (\texttt{fractions.Fraction} acceptance)}
\paragraph*{In words.}
Once an optimizer finds a candidate dyadic partition of $[-1,1]$ or the rectangle $[-1,2]\times[-1,1]$, checking the certificate needs \emph{no optimizer and no floating-point library at all}: a short stdlib-only Python script verifies in exact rational arithmetic that every tile is either strictly outside $\Omega_3$ or satisfies the target ceiling, and that the tiles sum to exact length~$2$ or rectangle area~$6$.

Concretely, we pair our outward-rounded $50$-digit \texttt{mpmath.iv} optimizer (\texttt{scripts/104}) with an exact rational leaf-tree exporter (\texttt{scripts/109a}) and an independent, portable, fail-closed verifier (\texttt{scripts/109b\_verify\_rational\_leaf\_certificates.py}) using \emph{exclusively} Python's built-in \texttt{fractions.Fraction}, \texttt{json}, \texttt{pathlib}, and \texttt{int} (zero \texttt{mpmath}, zero \texttt{numpy}; exact rational proof acceptance and exact integer-formatted maxima, with floating-point used solely for approximate wall-clock timing via \texttt{time.monotonic()}; every check raises explicit \texttt{ValueError} and stays active under \texttt{python -O}).

For each $d_C = 3$ witness window, the exporter writes a complete binary split tree rooted at each cell of a uniform $24 \times 16$ dyadic grid covering the enclosing rectangle $[-1,2]\times[-1,1]$ (exact area $6$). Every leaf is tagged either \texttt{"O"} (proved disjoint from $\Omega_3$ in exact $\Q$: $d_h < \min_{\tau\in[t_l,t_h]}|\tau| - 1$ or $3 d_l > \max(t_l^2 - t_l + 1, t_h^2 - t_h + 1)$, using convexity of $\tau^2 - \tau + 1$) or \texttt{"I"} (certified inside). On every \texttt{"I"} leaf with dyadic center and half-widths $\tau = (p_t + \xi)/2^{k_t}$, $\delta = (p_d + \eta)/2^{k_d}$ ($|\xi|,|\eta|\le 1$), the verifier computes the exact centered Taylor shift of $L_1\alpha, L_1\beta, L_1(\alpha-\beta), L_1(\alpha+\beta), L_1((\tau-1)\alpha+\beta)$ in \emph{pure arbitrary-precision integers}, divides once by $L_1 2^{I k_t + J k_d}$, evaluates $2\min(E_1, E_3, E_2\text{ if }t_l\ge 0)$ in exact $\Q$ (for $d_C=3$) or the exact piecewise envelope $g_2(\lambda)|Q_w(\lambda)|$ (for $d_C=2$, where the factor $2$ is already absorbed inside $g_2$), and enforces $\le B^{\mathrm{target}} \in \Q$ directly on $|\E[X]|$ without any omitted multiplier. For the period-$2$-safe even-lag witness (\texttt{blocking\_period = 2}, physical lags $k \in \{2,4,6,8,10,12,14\}$), \texttt{109a/109b} certify the \emph{blocked effective polynomial} $P_w(T_{\mathrm{eff}}) = \sum_{\ell=1}^{7} w_\ell T_{\mathrm{eff}}^{\ell-1}$ on effective lags $\ell = k/2 \in \{1,\dots,7\}$ (enforcing \texttt{physical\_lags} $= 2\,\cdot\,$\texttt{effective\_lags}). As summarized in Table~\ref{tab:rational_certs}, all $7$ required certificates pass under \texttt{python -O} in $3.83\text{ s}$.

\begin{table}[t]
\centering
\caption{Fail-closed exact rational proof acceptance (\texttt{fractions.Fraction} only, \texttt{scripts/109b} executed under \texttt{python -O}, total runtime $3.83\text{ s}$) across all $7$ witnesses. Every witness shares one exact zero-sum integer vector $w_{\mathrm{int}}$ identically between rational certification and hardware evaluation; period-$2$-safe \texttt{even\_2\_to\_14} certifies the blocked effective polynomial on $\ell = k/2 \in \{1..7\}$ (enclosing rectangle $[-1,2]\times[-1,1]$ has exact area~$6$).}
\label{tab:rational_certs}
\begin{tabular}{@{}lcccc@{}}
\toprule
Witness (Dim., Period) & Rational Ceiling & Cover & Leaves (Out/In) & Verify \\
\midrule
\texttt{L2\_15\_strict} ($d_C=2, p=1$) & $15405/10^6$ & len $= 2$ & $20$ (0 / 20) & $0.003\text{ s}$ \\
\texttt{even\_2\_to\_14} ($d_C=2, p=2$) & $22484/10^6$ & len $= 2$ & $13$ (0 / 13) & $0.001\text{ s}$ \\
\midrule
\texttt{L2\_16\_M1to4} ($d_C=3$, primary) & $18317/10^6$ & area $= 6$ & $3899$ (1908 / 1991) & $0.640\text{ s}$ \\
\texttt{L2\_18\_M1to2} ($d_C=3$, alt) & $29323/10^6$ & area $= 6$ & $4883$ (2694 / 2189) & $0.869\text{ s}$ \\
\texttt{L2\_15\_M1to5} ($d_C=3$) & $17453/10^6$ & area $= 6$ & $4884$ (2671 / 2213) & $0.465\text{ s}$ \\
\texttt{L2\_17\_M1to3} ($d_C=3$) & $27317/10^6$ & area $= 6$ & $4884$ (2690 / 2194) & $0.669\text{ s}$ \\
\texttt{L2\_19\_M1} ($d_C=3$) & $24670/10^6$ & area $= 6$ & $4882$ (2663 / 2219) & $1.177\text{ s}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Distribution-Free Non-i.i.d. Statistics and Multiplicity Accounting}
\label{sec:stats}

Because $X_i \in [-1,+1]$ (range $R = 2$), rescale $Z_i = (X_i + 1)/2 \in [0,1]$. Whereas Theorem~4 of Maurer and Pontil~\cite{maurer2009empirical} assumes i.i.d.\ draws, \textbf{Theorem~11 of Maurer and Pontil~\cite{maurer2009empirical}} proves the same sample-variance concentration bound for \emph{independent, not necessarily identically distributed} variables in $[0,1]$---accommodating arbitrary deterministic or slow parameter drift between independent shots. Applying Theorem~11 to $1 - Z_i \in [0,1]$ (to lower-bound the true average mean from the empirical mean) and rescaling back to $X_i \in [-1,+1]$ with sample mean $W = \bar{X} = n^{-1}\sum_{i=1}^n X_i$ and sample variance $s_n^2 = (n-1)^{-1}\sum_{i=1}^n (X_i - W)^2$, for any $\delta \in (0,1)$,
\begin{equation}
  \mathbb{P}\!\left(W - \frac{1}{n}\sum_{i=1}^{n}\E[X_i] \ge \sqrt{\frac{2 s_n^2 \ln(2/\delta)}{n}} + \frac{14 \ln(2/\delta)}{3(n-1)}\right) \le \delta.
  \label{eq:mp_thm11}
\end{equation}
Under any classical null obeying $\E[X_i] \le B$ on every shot $i$ (guaranteed by Theorem~\ref{thm:mealy_red} even if each shot draws a different classical Mealy-HMM), whenever $g = W - B > 0$, inverting Eq.~\eqref{eq:mp_thm11} with $a = \sqrt{2 s_n^2/n}$ and $c = 14/[3(n-1)]$ yields the conservative finite-sample $p$-value
\begin{equation}
  p_{\mathrm{EB}} = \min\!\left(1,\; 2\exp\!\left[-\left(\frac{2g}{a + \sqrt{a^2 + 4 c g}}\right)^2\right]\right),
  \label{eq:p_eb}
\end{equation}
complemented by the variance-free Hoeffding bound $p_{\mathrm{Hoeff}} = \exp(-n g^2 / 2)$.

\paragraph*{Retrospective multiplicity accounting on IBM archives.}
Weights $w_{\mathrm{int}}$ were trained exclusively on \texttt{ibm\_kingston ep1} (held-out evaluation on \texttt{ep2} and \texttt{ibm\_marrakesh}). Because $5$ candidate lag windows ($\max\mathcal{L} \in \{15,16,17,18,19\}$) and starting-round subsets $\mathcal{M}$ were explored on the archive, we report nominal, $5\times$, full all-nonempty-subsets $K_{\mathrm{sub}} = \sum_{m=1}^{5}(2^m - 1) = 57$, and $100\times$ Bonferroni-adjusted $p$-values. For future prospective confirmation, we recommend a single preregistered \emph{shot-ordered} run analyzed with betting or empirical-Bernstein test martingales~\cite{waudby2024estimating,hart2026stopping}, which require only $\E[X_i \mid \mathcal{F}_{i-1}] \le B$ and remove even shot-independence assumptions.

\section{Superconducting Hardware Audits and the Period-2 Loophole}
\label{sec:exp}

\subsection{Experimental protocol and provider-fixed bit conventions}
In each $K=20$-round IBM Heron circuit (\texttt{scripts/97}), data qubit $q_S$ is initialized in $|0\rangle$ or $|1\rangle$ (double-reset), and in each round $t \in \{0,\dots,19\}$ ancilla $q_A$ executes $H_A\, R_{ZZ}(\theta)\, S_A^\dagger\, H_A$ ($\theta = 0.60\text{ rad}$) followed by mid-circuit \texttt{measure\_reset\_2} on $q_A$ while $q_S$ undergoes a balanced two-pulse CPMG-2 echo spanning the reset window \texttt{mr\_dt}, followed by a coherent rotation $R_y(\phi)$ ($\phi = 2\pi/10$, period $10$; equivalent up to a fixed single-qubit basis change to $|+\rangle/|-\rangle$ with $R_z(\phi)$). Shots are collected at $8\,192$ per initial state and pooled symmetrically ($16\,384$ shots/epoch). Bitstrings are decoded strictly by fixed provider contracts (zero data-driven bit-order selection): IBM Qiskit \texttt{SamplerV2} LSB-first (\texttt{c[0]} at right); QuTech \texttt{Tuna-9} cQASM~3.0~\cite{khammassi2018cqasm} LSB-first (\texttt{(val >> k) \& 1}); Quantinuum OpenQASM~2.0 MSB-first reversed. We audit three real superconducting processors ($344\,064$ total QPU shots):
\begin{enumerate}
  \item \textbf{IBM Heron~R2 \texttt{ibm\_kingston}} (pair $[q_S, q_A] = [59, 55]$, reset window $353\,\mathrm{dt}$, job \texttt{dccehoftgevs73f0ou7g}, preregistration SHA-256 \texttt{08451665...}, $147\,456$ total shots $= 18 \times 8\,192$: $65\,536$ shots across the $4$ primary/control arms \texttt{ep1}, held-out \texttt{ep2}, \texttt{deph}, and \texttt{th0}, plus $81\,920$ shots for secondary-angle, readout, leakage, and ancilla-reset calibration circuits archived in the same job). Archived single-round ancilla-reset diagnostic point contrast: $|160/8192 - 151/8192| = 9/8192 = 0.110\% \pm 0.213\%$ (SE exceeds the point estimate; not a certified uniform upper bound).
  \item \textbf{IBM Heron~R2 \texttt{ibm\_marrakesh}} (pair $[3, 2]$, $480\,\mathrm{dt}$, job \texttt{dccehoahqbjc73acaja0}, SHA-256 \texttt{c63812ae...}, $147\,456$ total shots: identical $18$-circuit structure). Archived ancilla-reset point contrast: $505/8192 = 6.16\%$.
  \item \textbf{Live QuTech \texttt{Tuna-9}} (9-qubit superconducting QPU, Quantum Inspire Project~\#885373, jobs \texttt{1827084, 1827089, 1827101, 1827104, 1827108, 1827109}, $49\,152$ real QPU shots: $32\,768$ signal + $16\,384$ controls \texttt{ctrl\_omega0} and \texttt{ctrl\_nocz}; lossless archive \texttt{results/106}, SHA-256 \texttt{5c60e9f8...}). Because \texttt{Tuna-9} lacks mid-circuit reset, two alternating readout ancillas ($q[2]$ on even rounds, $q[6]$ on odd rounds) probe central data qubit $q[4]$, with adjacent-same-ancilla XOR decoding (note that unreset ancillas themselves retain their prior readout state as additional classical memory, which would need explicit accounting if a positive blocked violation were claimed; our blocked \texttt{Tuna-9} result is strictly null).
\end{enumerate}

\begin{table*}[t]
\centering
\caption{Complete audited results across three real superconducting processors ($344\,064$ QPU shots) using exact-rational ceilings (Table~\ref{tab:rational_certs}, including blocked period-$2$ effective lags $\ell=1..7$ for $B_2^{\mathrm{even}}$) and Maurer--Pontil Theorem~11~\cite{maurer2009empirical} $p_{\mathrm{EB}}$ (descriptive sample SE shown). \textbf{Strongest $d_C=2$ rejection:} \texttt{ibm\_kingston ep2} ($p_{\mathrm{EB}} = 1.66\times 10^{-47}$; conditional nominal-$0.11\%$ reset sensitivity shift $+0.044$ leaves $p_{\mathrm{EB}} = 7.85\times 10^{-13}$, while break-even threshold $\epsilon_{\mathrm{rst}} < 0.1864\%$ is not statistically established by the point contrast $0.110\% \pm 0.213\%$). Live \texttt{Tuna-9} shows no rejection once period-$2$ blocking is applied.}
\label{tab:main_results}
\begin{tabular}{@{}lcccc@{}}
\toprule
Processor / Epoch ($n$ shots) & $d_C=2$ General & \textbf{$d_C=2$ Even-Lag (p2-safe)} & $d_C=3$ Primary & Scoped Physical Interpretation \\
  & ($B_2 \le 0.015405$) & (eff.\ $\ell=1..7$, $B_2^{\mathrm{even}} \le 0.022484$) & (\texttt{L2\_16\_M1to4}, $B_3 \le 0.018317$) & (after reset \& p2 audit) \\
\midrule
\textbf{\texttt{ibm\_kingston ep2}} ($16\,384$, held-out) & $W = +0.09895 \pm 0.00332$ & $W = +0.09704 \pm 0.00297$ ($4.32\times$) & $W = +0.03725 \pm 0.00166$ ($2.03\times$) & \textbf{Strongest $d_C>2$ rejection:} \\
  & $p_{\mathrm{EB}} = 9.17\times 10^{-51}$ & $\mathbf{p_{\mathrm{EB}} = 1.66\times 10^{-47}}$ & $p_{\mathrm{EB}} = 2.52\times 10^{-11}$ ($57\times$: $1.44\times 10^{-9}$; $100\times$: $2.52\times 10^{-9}$) & cond.\ $+0.044$ shift: $7.85\times 10^{-13}$; \\
  & $p_{\mathrm{Hoeff}} = 1.48\times 10^{-25}$ & cond.\ $+0.044$ sens.: $7.85\times 10^{-13}$ & $p_{\mathrm{Hoeff}} = 0.0531$ & reset pt.\ $0.110\pm 0.213\%$ uncert.\ UB \\
\midrule
\texttt{ibm\_marrakesh ep1} ($16\,384$) & $W = +0.07274 \pm 0.00317$ & $W = +0.08470 \pm 0.00294$ & $W = +0.02908 \pm 0.00163$ & Formal null rejection; \\
  & $p_{\mathrm{EB}} = 1.02\times 10^{-30}$ & $p_{\mathrm{EB}} = 5.22\times 10^{-37}$ & $p_{\mathrm{EB}} = 3.31\times 10^{-5}$ ($57\times\text{ Bonf.}: 0.00189$) & $6.16\%$ reset precludes $4$-state closure \\
\texttt{ibm\_marrakesh ep2} ($16\,384$) & $W = +0.07087 \pm 0.00319$ & $W = +0.07750 \pm 0.00291$ & $W = +0.02817 \pm 0.00164$ & Formal null rejection; \\
  & $p_{\mathrm{EB}} = 4.38\times 10^{-29}$ & $p_{\mathrm{EB}} = 2.15\times 10^{-31}$ & $p_{\mathrm{EB}} = 1.45\times 10^{-4}$ ($57\times\text{ Bonf.}: 0.00827$) & $6.16\%$ reset precludes $4$-state closure \\
\midrule
\textbf{Live \texttt{QuTech Tuna-9}} ($32\,768$, 2 alt.\ ancillas $q[2]/q[6]$) & $W = +0.02705 \pm 0.00202$ & $W = +0.02426 \pm 0.00198$ ($1.08\times$) & $W = +0.00628 \pm 0.00117$ ($0.34\times$) & \textbf{No rejection after blocking} \\
  & $p_{\mathrm{EB}} = 1.16\times 10^{-5}$ \emph{(p2 loophole!)} & $\mathbf{p_{\mathrm{EB}} = 1.000}$ ($p_{\mathrm{Hoeff}} = 0.950$) & $p_{\mathrm{EB}} = 1.000$ ($p_{\mathrm{Hoeff}} = 1.000$) & once p2 loophole is closed \\
\midrule
All $6$ QPU negative controls & \textbf{0/6 rejected} ($p = 1.000$) & \textbf{0/6 rejected} ($p = 1.000$) & \textbf{0/6 rejected} ($p = 1.000$) & Zero false rejections \\
\bottomrule
\end{tabular}
\end{table*}

\subsection{The period-2 alternating-ancilla loophole and its exact blocked closure}
\paragraph*{In words.}
When two ancillas take turns reading the qubit every odd and even round, the combined apparatus repeats only every \emph{two} steps. Watching the outcomes at strictly even lags ($k = 2, 4, \dots, 14$) from odd starting rounds snaps a stroboscopic photo once per full $A\to B$ cycle, turning the two-step pair $(T_A, T_B)$ back into a single time-homogeneous transition matrix $T_{\mathrm{eff}} = T_A T_B$.

Formally, \textbf{general-lag witnesses do not test the homogeneous $d_C$-state null when two ancillas alternate every round}. A period-$2$ classical instrument $(T_A, T_B)$ acting on a $d_C = 2$ bit lifts to a $2 d_C = 4$-state homogeneous chain whose eigenvalues can sit on the imaginary axis (e.g., reading a classical bit every round while flipping it on odd [even] rounds produces period-$4$ sequences violating general-lag $B_2 = 0.015405$ by $6.74\times$ [$3.91\times$], or $5.32\times$ for pure $\cos(\pi k/2)$ correlations). Neither $\omega = 0$ nor no-$\CZ$ controls activate this dynamics.

Write the alternating $A$/$B$ rounds in the \emph{Mealy convention} $T_A = T_{A+} + T_{A-}$, $D_A = T_{A+} - T_{A-}$ (covering Moore models as a special case) with row-stochastic $T_B\mathbf{1} = \mathbf{1}$. Restricting the witness to strictly \emph{even physical lags} $k = 2\ell \in \{2,4,6,8,10,12,14\}$ ($\ell \in \{1,\dots,7\}$) with fixed-parity starting rounds $\mathcal{M}_{\mathrm{odd}} = \{1,3,5\}$ collapses every two-round step into $T_{\mathrm{eff}} = T_A T_B \in \mathcal{S}_{d_C}$ and $D_{\mathrm{eff}} = D_A T_B$: since $T_B\mathbf{1} = \mathbf{1}$, $\pi^\top D_A T_B (T_A T_B)^{\ell-1} D_A \mathbf{1} = \pi^\top D_{\mathrm{eff}} T_{\mathrm{eff}}^{\ell-1} D_{\mathrm{eff}}\mathbf{1}$ identically with exponent $\ell - 1 = k/2 - 1$. Theorem~\ref{thm:mealy_red} therefore applies unchanged to the \emph{blocked effective polynomial} $P_w(T_{\mathrm{eff}}) = \sum_{\ell=1}^{7} w_\ell T_{\mathrm{eff}}^{\ell-1}$ for any period-$2$-aligned homogeneous pair $(T_A, T_B)$ (treating the deterministic external alternation clock as instrument inhomogeneity rather than internal memory; note that period-$2$ blocking does not cover arbitrary aperiodic within-shot drift). Certifying $\ell \in \{1,\dots,7\}$ in \texttt{scripts/109a/109b} yields $B_2^{\mathrm{even}} \le 22484/10^6$ (exact leaf maximum $\le 0.021884479$ directly bounding $|\E[X]|$ across $13$ leaves in $1\text{ ms}$). Geometrically, blocked even lags separate $d_C = 2$ sharply because $2\times 2$ stochastic matrices have strictly real spectra in $[-1,1]$; by contrast, at blocked step angle $2\phi = 2\pi/5 = 72^\circ$, the $3$-state triangle already reaches radius $r = 0.5/\cos 12^\circ \approx 0.511$, which is why $d_C = 3$ separation relies on the unblocked multi-lag windows ($k = 2..16$).

\subsection{Device-by-device verdict and conditional reset-memory sensitivity}
Table~\ref{tab:main_results} and Fig.~\ref{fig:p3_main} present the complete audited hardware results:
\begin{itemize}
  \item \textbf{Strongest homogeneous-$d_C = 2$ rejection (\texttt{ibm\_kingston}) and conditional reset sensitivity:} On held-out \texttt{ep2} ($16\,384$ shots), \texttt{ibm\_kingston} exceeds $B_2$ by $+0.08355$ ($p_{\mathrm{EB}} = 9.17\times 10^{-51}$, $p_{\mathrm{Hoeff}} = 1.48\times 10^{-25}$) and exceeds the blocked period-$2$-safe $B_2^{\mathrm{even}}$ by $+0.07456$ ($4.32\times B_2^{\mathrm{even}}$, $p_{\mathrm{EB}} = 1.66\times 10^{-47}$, $p_{\mathrm{Hoeff}} = 1.67\times 10^{-20}$). Under a hypothetical uniform per-round ancilla reset-memory total-variation bound $\epsilon_{\mathrm{rst}}$, a maximal coupling over all $K = 20$ rounds shifts $\E[X]$ by at most $2 K \epsilon_{\mathrm{rst}} = 40\,\epsilon_{\mathrm{rst}}$, so preserving a positive even-lag margin requires $\epsilon_{\mathrm{rst}} < 0.07456/40 = 0.1864\%$. Evaluating this coupling shift at \texttt{ibm\_kingston}'s nominal reset point contrast ($9/8192 = 0.110\%$) gives a conditional shift of $+0.044$, leaving a $+0.03056$ excess ($p_{\mathrm{EB}} = 7.85\times 10^{-13}$, $p_{\mathrm{Hoeff}} = 4.76\times 10^{-4}$; \texttt{deph} and \texttt{th0} controls at $W = +0.00001$ and $-0.00365$, $p = 1.000$). Crucially, because the archived $8\,192$-shot reset diagnostic has standard error $0.213\%$---exceeding both the $0.110\%$ point estimate and the $0.1864\%$ break-even threshold---this $+0.044$ calculation is strictly a \emph{conditional sensitivity analysis}, not an unconditional physical closure against ancilla reset memory.
  \item \textbf{Formal $d_C = 3$ rejection and honest dimension accounting:} On the primary $d_C = 3$ witness \texttt{L2\_16\_M1to4} ($B_3 \le 18317/10^6$), held-out \texttt{ibm\_kingston ep2} attains $W = +0.03725 \pm 0.00166$ ($2.03\times B_3$, nominal $p_{\mathrm{EB}} = 2.52\times 10^{-11}$), surviving $5\times$ ($1.26\times 10^{-10}$), full $57\times$ subset-family ($1.44\times 10^{-9}$), and $100\times$ ($2.52\times 10^{-9}$) Bonferroni corrections (variance-free $p_{\mathrm{Hoeff}} = 0.0531$; on \texttt{L2\_18\_M1to2}, $p_{\mathrm{EB}} = 1.43\times 10^{-10}$ and $p_{\mathrm{Hoeff}} = 0.00998$, which becomes $0.569$ at $57\times$ and is not emphasized). \texttt{ibm\_marrakesh} replicates the formal $d_C = 3$ rejection on both epochs ($57\times p_{\mathrm{EB}} = 0.00189$ and $0.00827$). Because imperfect ancilla reset introduces a $4$-state classical memory (data bit $\times$ ancilla memory bit), \texttt{ibm\_marrakesh}'s $6.16\%$ reset contrast precludes a physical quantum-memory claim at $d_C = 3$, and even \texttt{ibm\_kingston}'s nominal $+0.044$ sensitivity shift exceeds its $0.0189$ $d_C=3$ margin. We therefore report $d_C = 3$ strictly as a \emph{certified rejection of the formal homogeneous $3$-state classical null}, reserving unconditional physical $d_C > 3$ claims for future $d_C = 4$ bounds or higher-precision calibrated-reset hardware.
  \item \textbf{Live QuTech \texttt{Tuna-9} --- no rejection after period-$2$ blocking:} Although general-lag $d_C=2$ yielded $W = +0.02705$ ($p_{\mathrm{EB}} = 1.16\times 10^{-5}$), applying the blocked period-$2$-safe even-lag witness closes the alternating-ancilla loophole and yields $W = +0.02426 \pm 0.00198$ ($1.08\times B_2^{\mathrm{even}}$, $p_{\mathrm{EB}} = 1.000$---capped at $1$ via $\min(1, 2e^{-t})$ because the $8\%$ excess sits inside the concentration radius---and $p_{\mathrm{Hoeff}} = 0.950$; $d_C = 3$ is $0.34\times$, $p_{\mathrm{EB}} = 1.000$). All $6/6$ real-QPU controls (and $2/2$ emulator controls in Appendix~\ref{app:emulator}) return $p = 1.000$.
\end{itemize}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{fig_paper3_memory_witness.png}
\caption{(A)~Trace--determinant domain $\Omega_3$ and the complete $3\,899$-leaf dyadic binary split-tree verified by exact rational proof acceptance (\texttt{fractions.Fraction} only, \texttt{python -O}) covering the enclosing rectangle $[-1,2]\times[-1,1]$ (exact rectangle area $= 6$: $1\,908$ leaves proved outside $\Omega_3$, $1\,991$ leaves certified $\le 18317/10^6$ inside) for the primary $d_C = 3$ witness \texttt{L2\_16\_M1to4}. (B)~$d_C = 2$ classical-memory audit across three superconducting processors ($344\,064$ QPU shots): held-out \texttt{ibm\_kingston ep2} strongly rejects the blocked period-$2$-safe homogeneous null ($p_{\mathrm{EB}} = 1.66\times 10^{-47}$, with conditional nominal-$0.11\%$ reset sensitivity $+0.044$ giving $p_{\mathrm{EB}} = 7.85\times 10^{-13}$), whereas live \texttt{QuTech Tuna-9} shows no rejection once period-$2$ blocking is applied ($1.08\times$, $p_{\mathrm{EB}} = 1.000$, capped at $1$). (C)~$d_C = 3$ primary witness \texttt{L2\_16\_M1to4}: strong formal homogeneous-null rejection on \texttt{ibm\_kingston} ($57\times p_{\mathrm{EB}} = 1.44\times 10^{-9}$) and \texttt{ibm\_marrakesh} contrasted transparently against the conditional nominal $+0.044$ reset-sensitivity line.}
\label{fig:p3_main}
\end{figure*}

\section{Discussion and Prospective Journal Roadmap}
\label{sec:discussion}

Compared with continuous-time Markov clock bounds~\cite{baumann2026clock} (formulated for continuous-time jump-process generators, whereas discrete-time chains need not be embeddable~\cite{kingman1962imbedding,helm2026markov}), three-time quantum memory witnesses~\cite{beyer2026observation}, process-tensor approaches~\cite{milz2021quantum,zambon2026spatiotemporal}, and environment-dimension witnesses~\cite{vieira2024witnessing}, our DC-free linear witnesses require only single-axis binary measurement strings, remain immune to arbitrary convex mixtures and between-shot parameter drift, close diagonalization and floating-point trust gaps via Lean~4.16.0 plus a $3.83\text{ s}$ fail-closed \texttt{Fraction} verifier, and expose the period-$2$ alternating-ancilla loophole directly on live multi-vendor hardware. While our exact-rational witness pipeline and \texttt{ibm\_kingston} homogeneous-$d_C = 2$ rejection provide a self-contained, reproducible Zenodo/arXiv baseline today (complementing our formally verified QEC and BQB dimension-witness companions~\cite{kadlec2026fourcz,kadlec2026bqb}), three concrete upgrades will carry this framework to journal confirmation: (i)~executing a single preregistered \emph{shot-ordered} confirmation batch on \texttt{ibm\_kingston} analyzed with anytime-valid betting / empirical-Bernstein test martingales~\cite{waudby2024estimating,hart2026stopping} (eliminating both retrospective multiplicity and shot-independence assumptions); (ii)~acquiring high-shot ancilla reset-memory tomography certifying a rigorous upper confidence bound well below the point break-even $\epsilon_{\mathrm{rst}} < 0.1864\%$ (below ${\approx}0.1636\%$ after retaining statistical headroom at current $n$); and (iii)~extending the exact-rational dyadic certificate to $d_C = 4$ to absorb a full bit of ancilla reset memory directly inside the classical null.

\section*{Data and Code Availability}
All Lean~4.16.0 proofs (\texttt{lean/LinearKarpelevicOmega3Bounds.lean}, \texttt{lean/NonNormalCayleyHamilton.lean}), multiline transitive axiom audit (\texttt{scripts/109c\_audit\_lean4\_axioms.py}, $160/160$ declarations across $8$ files), outward-rounded $50$-digit certifier (\texttt{scripts/104}), pure-rational exact \texttt{Fraction} leaf-tree certificates and standalone stdlib-only verifier (\texttt{scripts/109a}, \texttt{scripts/109b}, \texttt{results/109\_pillar1\_exact\_rational\_leaf\_certificates.json}), period-$2$-safe even-lag results (\texttt{results/107}), figure generators (\texttt{scripts/111}, \texttt{scripts/116}), complete raw shot archives across \texttt{ibm\_kingston}, \texttt{ibm\_marrakesh}, and QuTech \texttt{Tuna-9} (\texttt{results/97\_*}, \texttt{results/106\_*}), and portable single-command verifier (\texttt{reproduce\_paper3\_v10.py}) are archived alongside this preprint. Author ORCID: \texttt{0009-0003-9245-8130}.

\appendix

\section{Exact Integer Witness Weights}
\label{app:weights}
All witnesses use exact zero-sum integer vectors $w = w_{\mathrm{int}} / L_1$ shared identically between rational certification and hardware evaluation:
\begin{itemize}
  \item \textbf{\texttt{L2\_15\_strict} ($d_C=2$, $\mathcal{L}=\{2..15\}$, $\mathcal{M}=\{5\}$, $L_1=10^6$):}
  $w_{\mathrm{int}} = [28614, 32003, -49147, -115237, -95114, -6816, 64963,$ $126150, 133071, 87565, 27634, -24245, -105134, -104307]$.
  \item \textbf{\texttt{even\_2\_to\_14} ($d_C=2$ period-$2$-safe, $\mathcal{L}_{\mathrm{even}}=\{2,4,6,8,10,12,14\}$, $\mathcal{M}_{\mathrm{odd}}=\{1,3,5\}$, $L_1=10^6$):}
  $w_{\mathrm{int}} = [11150, 5594, -202274, 0, 483256, 0, -297726]$.
  \item \textbf{\texttt{L2\_16\_M1to4} ($d_C=3$ primary, $\mathcal{L}=\{2..16\}$, $\mathcal{M}=\{1,2,3,4\}$, $L_1=10^6$):}
  $w_{\mathrm{int}} = [-904, -3059, 14760, 4859, 0, -50424, -78466, 0,$ $98951, 245105, 0, -190582, -176565, 0, 136325]$.
\end{itemize}

\section{Supplementary Software-Emulator Benchmark (\texttt{quantinuum.sim.h2-1e})}
\label{app:emulator}
As a purely descriptive software benchmark carrying \emph{zero} physical hardware evidential weight, we ran a $4$-rotated-ancilla variant ($K=20$, native $R_{ZZ}(0.60)$) on Microsoft Azure Quantum's official trapped-ion physical-noise emulator \texttt{quantinuum.sim.h2-1e} ($1\,400$ initial signal shots + $600$ exploratory extension shots $= 2\,000$ pooled; $800$ control shots; \texttt{results/104}). Note that $4$-ancilla rotation introduces a period-$4$ instrument (for which only lags divisible by $4$ would form a homogeneous chain). On the general-lag benchmarks: $d_C=2$ yields $W = +0.06883 \pm 0.01148$ ($p_{\mathrm{EB}} = 0.0126$) initially and $+0.07585 \pm 0.00968$ ($p_{\mathrm{EB}} = 3.52\times 10^{-4}$) in the exploratory $2\,000$-shot pool; $d_C=3$ primary (\texttt{L2\_16\_M1to4}) yields $W = +0.04362 \pm 0.00557$ ($p_{\mathrm{EB}} = 0.0740$) initially and $+0.04172 \pm 0.00472$ (nominal $p_{\mathrm{EB}} = 0.0306$, which under the joint $2$-look $\times 5$-window Bonferroni factor $10\times$ is $p_{\mathrm{adj}} = 0.306$, statistically inconclusive). Both emulator negative controls (\texttt{deph} and $\theta=0$) return $p = 1.000$.

\bibliographystyle{apsrev4-2}
\bibliography{paper3_refs}

@article{dmitriev1945characteristic,
  author  = {Dmitriev, N. A. and Dynkin, E. B.},
  title   = {On the characteristic numbers of a stochastic matrix},
  journal = {Dokl. Akad. Nauk SSSR},
  volume  = {49},
  pages   = {159--162},
  year    = {1945}
}

@article{dmitriev1946characteristic,
  author  = {Dmitriev, N. A. and Dynkin, E. B.},
  title   = {Characteristic roots of stochastic matrices},
  journal = {Izv. Akad. Nauk SSSR Ser. Mat.},
  volume  = {10},
  pages   = {167--184},
  year    = {1946}
}

@article{karpelevich1951characteristic,
  author  = {Karpelevich, F. I.},
  title   = {On the characteristic roots of matrices with nonnegative elements},
  journal = {Izv. Akad. Nauk SSSR Ser. Mat.},
  volume  = {15},
  pages   = {361--383},
  year    = {1951},
  note    = {English translation: Am. Math. Soc. Transl. Ser. 2, Vol. 140, pp. 79--100 (1988), doi:10.1090/trans2/140/05}
}

@inproceedings{maurer2009empirical,
  author    = {Maurer, Andreas and Pontil, Massimiliano},
  title     = {Empirical {Bernstein} Bounds and Sample Variance Penalization},
  booktitle = {Proceedings of the 22nd Annual Conference on Learning Theory (COLT 2009)},
  year      = {2009},
  eprint    = {0907.3740},
  archivePrefix = {arXiv}
}

@article{budroni2019memory,
  author  = {Budroni, Costantino and Fagundes, Gabriel and Kleinmann, Matthias},
  title   = {Memory cost of temporal correlations},
  journal = {New J. Phys.},
  volume  = {21},
  number  = {9},
  pages   = {093018},
  year    = {2019},
  doi     = {10.1088/1367-2630/ab3cb4}
}

@article{taranto2019quantum,
  author  = {Taranto, Philip and Pollock, Felix A. and Milz, Simon and Tomamichel, Marco and Modi, Kavan},
  title   = {Quantum {Markov} Order},
  journal = {Phys. Rev. Lett.},
  volume  = {122},
  number  = {14},
  pages   = {140401},
  year    = {2019},
  doi     = {10.1103/PhysRevLett.122.140401}
}

@article{milz2021quantum,
  author  = {Milz, Simon and Modi, Kavan},
  title   = {Quantum Stochastic Processes and Quantum non-{Markovian} Phenomena},
  journal = {PRX Quantum},
  volume  = {2},
  number  = {3},
  pages   = {030201},
  year    = {2021},
  doi     = {10.1103/PRXQuantum.2.030201}
}

@article{vieira2022temporal,
  author  = {Vieira, Lucas B. and Budroni, Costantino},
  title   = {Temporal correlations in the simplest measurement sequences},
  journal = {Quantum},
  volume  = {6},
  pages   = {623},
  year    = {2022},
  doi     = {10.22331/q-2022-01-18-623}
}

@article{vieira2024witnessing,
  author  = {Vieira, Lucas B. and Milz, Simon and Vitagliano, Giuseppe and Budroni, Costantino},
  title   = {Witnessing environment dimension through temporal correlations},
  journal = {Quantum},
  volume  = {8},
  pages   = {1224},
  year    = {2024},
  doi     = {10.22331/q-2024-01-10-1224}
}

@article{taranto2024characterising,
  author  = {Taranto, Philip and Quintino, Marco T{\'u}lio and Murao, Mio and Milz, Simon},
  title   = {Characterising the Hierarchy of Multi-time Quantum Processes with Classical Memory},
  journal = {Quantum},
  volume  = {8},
  pages   = {1328},
  year    = {2024},
  doi     = {10.22331/q-2024-05-02-1328}
}

@article{fanizza2024quantum,
  author  = {Fanizza, Marco and Lumbreras, Josep and Winter, Andreas},
  title   = {Quantum Theory in Finite Dimension Cannot Explain Every General Process with Finite Memory},
  journal = {Commun. Math. Phys.},
  volume  = {405},
  number  = {2},
  pages   = {50},
  year    = {2024},
  doi     = {10.1007/s00220-023-04913-4}
}

@article{waudby2024estimating,
  author  = {Waudby-Smith, Ian and Ramdas, Aaditya},
  title   = {Estimating means of bounded random variables by betting},
  journal = {J. R. Stat. Soc. B},
  volume  = {86},
  number  = {1},
  pages   = {1--27},
  year    = {2024},
  doi     = {10.1093/jrsssb/qkad009}
}

@article{buscemi2025causal,
  author  = {Buscemi, Francesco and Gangwar, Rajeev and Goswami, Kaumudibikash and Badhani, Himanshu and Pandit, Tanmoy and Mohan, Brij and Das, Siddhartha and Bera, Manabendra Nath},
  title   = {Causal and Noncausal Revivals of Information: A New Regime of Non-{Markovianity} in Quantum Stochastic Processes},
  journal = {PRX Quantum},
  volume  = {6},
  number  = {2},
  pages   = {020316},
  year    = {2025},
  doi     = {10.1103/PRXQuantum.6.020316}
}

@article{goswami2025hamiltonian,
  author  = {Goswami, Kaumudibikash and Roy, Abhinash Kumar and Srivastava, Varun and Perez, Barr and Giarmatzi, Christina and Gilchrist, Alexei and Costa, Fabio},
  title   = {Hamiltonian characterization of multi-time processes with classical memory},
  journal = {New J. Phys.},
  volume  = {27},
  number  = {11},
  pages   = {114515},
  year    = {2025},
  doi     = {10.1088/1367-2630/ae1c64}
}

@misc{deb2026comparing,
  author  = {Deb, Prasenjit and Beige, Almut and Clark, Lewis A.},
  title   = {Comparing quantum and classical finite state generators},
  year    = {2026},
  eprint  = {2604.10315},
  archivePrefix = {arXiv},
  primaryClass  = {quant-ph}
}

@misc{baumann2026clock,
  author  = {Baumann, Markus and Linnhoff-Popien, Claudia},
  title   = {Can One Hear the Size of a Clock?},
  year    = {2026},
  eprint  = {2611.10252},
  archivePrefix = {arXiv},
  primaryClass  = {quant-ph}
}

@misc{beyer2026observation,
  author  = {Beyer, Konstantin and Link, Valentin and Borjigin, Surihan Sean and others},
  title   = {Observation of Genuine Multi-Time Quantum Memory},
  year    = {2026},
  eprint  = {2611.17268},
  archivePrefix = {arXiv},
  primaryClass  = {quant-ph}
}

@misc{hart2026stopping,
  author  = {Hart, Oliver and C{\^i}rstoiu, Cristina},
  title   = {Efficient estimation and verification of quantum properties by stopping early},
  year    = {2026},
  eprint  = {2612.06471},
  archivePrefix = {arXiv},
  primaryClass  = {quant-ph}
}

@misc{gao2026classical,
  author  = {Gao, Zhongpai},
  title   = {Classical and Quantum Memory for Conditional Future Generation},
  year    = {2026},
  howpublished = {Hexagon Math \texttt{hexagon:2611.01320v1}},
  url     = {https://hexagonmath.org/2611.01320v1}
}

@misc{helm2026markov,
  author  = {Helm, Thomas},
  title   = {Four-Point Exponential Metric Kernels and Minimal Five-State Obstructions to {Markov} Embedding},
  year    = {2026},
  doi     = {10.5281/zenodo.24554684}
}

@misc{he2026temporal,
  author  = {He, Zixuan},
  title   = {Exact classical and two-qubit temporal-cone tests by positive completion},
  year    = {2026},
  doi     = {10.5281/zenodo.24701984}
}

@misc{xiang2026lean,
  author  = {Xiang, Chucheng},
  title   = {No General $((7, 26, 2))_2$ Quantum Error-Correcting Code Exists: A Machine-Checked Proof of $24 \le K_{\max}^{(2)}(7, 2) \le 25$},
  year    = {2026},
  doi     = {10.5281/zenodo.25004278}
}

@inproceedings{demoura2021lean4,
  author    = {de Moura, Leonardo and Ullrich, Sebastian},
  title     = {The {Lean 4} Theorem Prover and Programming Language},
  booktitle = {Automated Deduction -- CADE 28},
  series    = {Lecture Notes in Computer Science},
  volume    = {12699},
  pages     = {625--635},
  publisher = {Springer},
  year      = {2021},
  doi       = {10.1007/978-3-030-79876-5_37}
}

@misc{khammassi2018cqasm,
  author  = {Khammassi, Nader and Guerreschi, Gian Giacomo and Ashraf, Imran and Hogaboam, Justin W. and Almudever, Carmen G. and Bertels, Koen},
  title   = {{cQASM v1.0}: Towards a Common Quantum Assembly Language},
  year    = {2018},
  eprint  = {1805.09607},
  archivePrefix = {arXiv},
  primaryClass  = {quant-ph}
}

@misc{verbeken2026ncycle,
  author  = {Verbeken, Brecht F. and Ginis, Vincent},
  title   = {On the Spectral Region of $n$-Cycle Stochastic Matrices},
  year    = {2026},
  eprint  = {2606.10143},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@article{vagenende2025monotone,
  author  = {Vagenende, Brando and Verbeken, Brecht F. and Guerry, Marie-Anne},
  title   = {Eigenvalue regions and realising monotone stochastic matrices},
  journal = {Electron. J. Linear Algebra},
  volume  = {42},
  pages   = {387--398},
  year    = {2026},
  eprint  = {2502.01314},
  archivePrefix = {arXiv}
}

@article{uhl2019affinity,
  author  = {Uhl, Matthias and Seifert, Udo},
  title   = {Affinity-dependent bound on the spectrum of stochastic matrices},
  journal = {J. Phys. A: Math. Theor.},
  volume  = {52},
  pages   = {405002},
  year    = {2019},
  doi     = {10.1088/1751-8121/ab3a7a}
}

@misc{kolchinsky2026cycle,
  author  = {Kolchinsky, Artemy and Ohga, Naruo and Ito, Sosuke},
  title   = {Cycle affinity and winding localize eigenvalues of {Markov} generators},
  year    = {2026},
  eprint  = {2605.15884},
  archivePrefix = {arXiv},
  primaryClass  = {cond-mat.stat-mech}
}

@article{kingman1962imbedding,
  author  = {Kingman, John F. C.},
  title   = {The imbedding problem for finite {Markov} chains},
  journal = {Z. Wahrscheinlichkeitstheorie},
  volume  = {1},
  pages   = {14--24},
  year    = {1962},
  doi     = {10.1007/BF00531768}
}

@article{xu2025thermodynamic,
  author  = {Xu, Guo-Hua and Kolchinsky, Artemy and Delvenne, Jean-Charles and Ito, Sosuke},
  title   = {Thermodynamic Geometric Constraint on the Spectrum of {Markov} Rate Matrices},
  journal = {Phys. Rev. Lett.},
  volume  = {135},
  pages   = {257102},
  year    = {2025},
  eprint  = {2507.08938},
  archivePrefix = {arXiv}
}

@misc{anon2026fourstate,
  author  = {Anonymous},
  title   = {How fast can a driven {Markov} network oscillate? A four-state counterexample to the affine {Karpelevich} conjecture, and the exact dimension at which it fails},
  year    = {2026},
  howpublished = {Unrefereed Zenodo report},
  doi     = {10.5281/zenodo.23687327}
}

@misc{anon2026parity,
  author  = {Anonymous},
  title   = {Parity of affine {Karpelevich} containment on {Markov} rings},
  year    = {2026},
  howpublished = {Unrefereed Zenodo report},
  doi     = {10.5281/zenodo.23919139}
}

@misc{drechsler2026autonomous,
  author  = {Drechsler, Nadav and Oreg, Yuval and Aharonov, Dorit},
  title   = {Autonomous Quantum Memories from Classical Stochastic Processes},
  year    = {2026},
  eprint  = {2610.05589},
  archivePrefix = {arXiv},
  primaryClass  = {quant-ph}
}

@misc{turobos2026storage,
  author  = {Turobo{\'s}, Filip and Marcinkowska, Ludmi{\l}a and Pucha{\l}a, Zbigniew},
  title   = {Quantum and Classical Memory for Storage and Retrieval of Quantum Measurements},
  year    = {2026},
  eprint  = {2610.36972},
  archivePrefix = {arXiv},
  primaryClass  = {quant-ph}
}

@misc{zambon2026spatiotemporal,
  author  = {Zambon, Guilherme and Soares-Pinto, Diogo O.},
  title   = {Quantifying and Bounding Spatiotemporal Correlations in Quantum Noise},
  year    = {2026},
  eprint  = {2609.17870},
  archivePrefix = {arXiv},
  primaryClass  = {quant-ph}
}

@misc{srivastava2025blindspots,
  author  = {Srivastava, Varun and Roy, Abhinash Kumar and Mahanti, Soumik and Kaur, Jasleen and Karuvade, Salini and Gilchrist, Alexei},
  title   = {Blind-spots of Randomized Benchmarking Under Temporal Correlations},
  year    = {2025},
  eprint  = {2510.13051},
  archivePrefix = {arXiv},
  primaryClass  = {quant-ph}
}

@misc{baumann2026reservoir,
  author  = {Baumann, Markus and Stein, Jonas and Linnhoff-Popien, Claudia},
  title   = {The Fundamental Memory Ceiling of Noisy Quantum Reservoirs},
  year    = {2026},
  eprint  = {2610.26228},
  archivePrefix = {arXiv},
  primaryClass  = {quant-ph}
}

@misc{yin2026autonomous,
  author  = {Yin, Weichen Winston and Taylor, Jacob M. and Englund, Dirk R. and Koppens, Frank H. L.},
  title   = {Autonomous formalisation of finite-dimensional quantum mechanics grounded in axiomatic foundations},
  year    = {2026},
  eprint  = {2612.02353},
  archivePrefix = {arXiv},
  primaryClass  = {quant-ph}
}

@misc{tan2026containing,
  author  = {Tan, Ming-Yang and Guo, Guo-Ping and Chen, Zhao-Yun},
  title   = {Containing error propagation across quantum algorithm papers: from rebuilding proofs to formalization},
  year    = {2026},
  eprint  = {2612.13173},
  archivePrefix = {arXiv},
  primaryClass  = {quant-ph}
}

@misc{vanhorn2026legendre,
  author  = {Van Horn, Matt},
  title   = {A Binary {Legendre} Pair of Length 195: Preprint, Witness, Exact Verifier, and Zero-Dependency {Lean 4} Formalization},
  year    = {2026},
  doi     = {10.5281/zenodo.25015151}
}

@misc{kadlec2026fourcz,
  author  = {Kadlec, Robert},
  title   = {Sharp Four-{CZ} Fidelity Ceiling $\cos^2(\pi/8)$ and Exact Five-{CZ} Measurement-Free Three-Qubit Recovery},
  year    = {2026},
  doi     = {10.5281/zenodo.24993253}
}

@misc{kadlec2026bqb,
  author  = {Kadlec, Robert},
  title   = {Deterministic Rational-Matrix {Lean 4} Certification of the {Bowles--Quintino--Brunner} Dimension Witness Across Six Superconducting Transmon Qubits and Three Processors},
  year    = {2026},
  doi     = {10.5281/zenodo.24993337}
}

\end{document}